\documentclass[11pt]{article}
\usepackage[a4paper,top=19mm,bottom=20mm,left=23mm,right=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Cohomological consistency via absorption and rectangularity},pdfauthor={Peiwei Wu and Qian Peng}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{terminallemma}{Lemma (conservative Mal'tsev terminal case)}
\newcommand{\Coh}{\mathsf{Coh}}
\newcommand{\alg}{\mathbf A}
\newcommand{\Fp}{\mathbb F_2}
\begin{document}
\begin{center}
{\LARGE Cohomological consistency via\\[2pt] absorption and rectangularity\par}
\vspace{5pt}{\large Peiwei Wu \qquad Qian Peng\par}
{\small The University of Melbourne \(\,\cdot\,\)
\href{mailto:qianpeng@student.unimelb.edu.au}{\nolinkurl{qianpeng@student.unimelb.edu.au}} (correspondence)\par}
\vspace{3pt}{\small Version 1.0 \(\,\cdot\,\) 3 December 2026 \(\,\cdot\,\)
\href{https://doi.org/10.5281/zenodo.24777755}{doi:10.5281/zenodo.24777755}\par}
\end{center}
\begin{abstract}
We prove that bounded cohomological consistency decides every finite template with a
conservative weak near-unanimity polymorphism. The variables may have arbitrary
lists. In Barto's reduction, we solve a smaller problem on a component of variable
domains and use its solution to replace values throughout that component.
Rectangularity makes the replacement a coordinate map on surviving local assignments,
so it transports every pinned integer witness at the original width. In the
terminal case those same witnesses distinguish choices in the trees of
Bodirsky and Moorhead and yield a satisfying assignment.
We also prove a criterion for general Taylor algebras. It suffices that each
absorption-free subalgebra embed subdirectly into its abelian and simple
nonabelian quotients. Integer averages select the abelian coordinates and
pinned witnesses select consistent values on the remaining isomorphism graphs.
A separate lifting argument treats prime-field vector-space extensions of the
cyclic three-colour tournament in which the vector operation is addition
with a colour-dependent translation satisfying the weak near-unanimity identities.
\end{abstract}

Ó Conghaile's Question 13 asks whether every fixed finite template with a weak
near-unanimity polymorphism is decided at bounded cohomological width~\cite{oc}.
A polymorphism is \emph{conservative} if its output is always one of its arguments.
This condition permits arbitrary unary restrictions. Bulatov proved the dichotomy for
conservative templates~\cite{bulatov}. Barto's proof reduces their tractable cases
to conservative Mal'tsev instances~\cite{barto}. A single instance may require
arbitrarily many domain restrictions in that reduction. Charging one unit of
cohomological width for each restriction would leave a bound depending on the input.

\begin{theorem}\label{main}
Let \(A\) be finite and let \(w\) be a conservative weak near-unanimity operation on \(A\).
For every \(r\ge1\) there is a width \(K\) at which \(\Coh_K\) decides all instances
with primitive relations of arity at most \(r\) preserved by \(w\).
In particular this holds for every finite conservative template admitting a weak
near-unanimity polymorphism.
\end{theorem}

Write \(\alg=(A;w)\). Here \(w\) is idempotent, has arity at least three, and takes
the same value in each placement of a single exceptional argument. All subsets of
\(A\) are closed under its terms. We write \(E\mathrel{\lhd}D\) if \(E\) is a nonempty
subalgebra of \(D\) and a term sends every tuple in \(D\) with at most one entry outside
\(E\) into \(E\). Write \(E\mathrel{\lhd\!\lhd}D\) if it is inclusion-minimal among
the absorbing subalgebras of \(D\), allowing \(E=D\). Call \(D\) absorption-free
when it has no proper absorbing subalgebra.

One term of arity \(h\ge2\) witnesses simultaneously all absorbing pairs of
subalgebras of \(\alg\). There are finitely many pairs. To combine two witnessing
terms \(s,t\), apply \(t\) to each row of a rectangular array of arguments and \(s\)
to the row outputs. For the first absorption at most one row can be bad. For the
second every row has at most one exceptional entry. Closure under both terms gives
the assertion, also for repeated compositions~\cite[Lemma VI.1]{barto}.
Fix such an \(h\). We will prove the bound
\[
 K_d=\max\{2r,3,h\}+(d-1)h
 \qquad(1\le d\le |A|)
\]
for lists of size at most \(d\). No optimality of this bound is required.

\section{Transporting a stable family}

For each variable set \(U\) of size at most \(k\), a stable family \(S\) gives
a nonempty set \(S(U)\) of assignments satisfying all constraints whose scopes lie
in \(U\). Restriction onto every subcontext is surjective. For each pin \(s\in S(T)\)
there are integer weights of total one on all \(S(U)\), compatible by marginalization
and equal to \(\delta_s\) on \(T\). Existence of such a family is acceptance by
\(\Coh_k\). A solution gives point masses. Unions of stable families are stable,
so an accepting instance has a greatest family. It is closed under terms of \(\alg\).
For the pointwise image under a polymorphism, lift an output pin to input pins,
take the product of their signed witnesses and push it through the operation.
Marginalization commutes with both steps, so the image is again stable.

A family of coordinate maps \(f_x\) transports a stable family whenever the images
of its sections satisfy the target constraints. Take images context by context.
Restrictions remain surjective. For each output pin choose a preimage pin and push
its witness forward, summing over fibres. This uses no extra width. The maps may
depend on \(x\) and on the instance.

\begin{lemma}[Simultaneous domain restriction]\label{minimal}
Let \(\alg\) be any fixed finite idempotent Taylor algebra, with a common
absorbing term of arity \(h\) as above. Let \(S\) be term-closed and stable
at width \(l\), and let \(\max\{3,h-1\}\le m\le l\).
There are choices \(E_x\mathrel{\lhd\!\lhd}S(\{x\})\) and a stable family at width
\(l-h+1\) supported on those \(E_x\), with all its sections in \(S\).
For \(0<|U|\le m\), the relation \(S(U)\cap\prod_{x\in U}E_x\) projects
onto every indicated \(E_x\).
\end{lemma}
\begin{proof}
Use as ordinary constraints all \(S(U)\) with \(|U|\le m\).
They agree on their unary and binary projections and include every triple of
distinct variables. This is a \((2,3)\)-minimal instance. Barto's minimal absorption
algorithm gives \(E_x\mathrel{\lhd\!\lhd}S(\{x\})\) whose restriction is
1-minimal~\cite[Theorem III.6]{barto}. In particular each of the displayed
constraints has a tuple inside the chosen domains.

For each \(Y\) of at most \(h-1\) variables, pin such a tuple \(a\in S(Y)\).
On \(U\) of size at most \(l-h+1\) take the sections that extend jointly with \(a\)
on \(U\cup Y\). For any pin of this slice use a witness pinned at its joint extension.
On \(V\cup Y\) filter the weights to sections equal to \(a\) on \(Y\), then
project to \(V\). All enlarged contexts contain \(Y\), so filtering commutes with
marginalization and the mass is one. This gives a stable family supported on the
prescribed domains throughout \(Y\).

Induct on \(|Y|\) at this same smaller width. For a larger \(Y\) choose \(h\)
different elements and take in turn a family for \(Y\) minus each element. Apply
the common absorbing term to these \(h\) families. At each coordinate of \(Y\)
at most one input can fall outside \(E_x\). The product construction gives the
required stable family. Term closure keeps its sections in \(S\). Take \(Y\) to
be the whole variable set.
\end{proof}

\section{Replacing values on a component}

Prove Theorem~\ref{main} by induction on the maximum allowed domain size \(d\),
and, at fixed \(d\) and fixed width \(k=K_d\), on the sum of the allowed domain sizes.
Take the greatest accepting family \(S\) and tighten all lists to
\(P_x=S(\{x\})\). This keeps \(S\) stable. Identify repeated arguments of a
constraint by diagonal substitution. The case \(d=1\) follows by inspecting each
scope. Nullary constraints can be checked directly.

Call a nonempty subset \(D\subseteq P_x\) bad if it has a proper absorbing
subalgebra. If there is a bad subset, work with the directed graph on all pairs
\((x,B)\), \(\varnothing\ne B\subseteq P_x\). There is an arrow
\((x,B)\to(y,S(x,y)^+[B])\), where \(S(x,y)^+[B]\) is the image of \(B\)
in the binary relation \(S(\{x,y\})\). Use the diagonal at \(x=y\).
Choose a maximal equivalence class of bad pairs under reachability in this full
graph, ordered by reachability. Paths may pass through good pairs.

For pairs in this class write \(D_x\) for the subset at \(x\), and \(W\) for
their variable set. These are unambiguous. In fact a path from \((x,B)\) to
\((y,C)\) gives \(S(x,y)^+[B]\subseteq C\): extend a prescribed endpoint
pair step by step using the three-variable projections, retaining its last endpoint.
A return path gives the reverse-direction inclusion. Surjectivity now implies
equality of the direct images in both directions. In particular every surviving
pair on \(W\) satisfies
\[
      a_x\in D_x\quad\Longleftrightarrow\quad a_y\in D_y.
      \tag{1}
\]
This is Barto's component property~\cite[Proposition III.3]{barto}. Fix \(o\in W\).
For \(z\notin W\) set \(D_z=S(o,z)^+[D_o]\). By extending an \((x,z)\)-pair
over \(o\), and conversely an \((o,z)\)-pair over \(x\), (1) gives
\(D_z=S(x,z)^+[D_x]\) for every \(x\in W\). Each \(D_z\) is absorption-free:
if it were bad, the direct arrow from \((o,D_o)\) and maximality would put
\((z,D_z)\) in the chosen class.

\paragraph{A smaller instance.}
On \(W\) condition the family on the event \(s(o)\in D_o\), at width \(k-1\).
For each \(U\subseteq W\) take the images of the sections on \(U\cup\{o\}\)
satisfying the event. Any pin has a joint extension with a specific value at \(o\).
The signed witness for that extension, filtered to the event before projection,
has mass one and remains compatible. The family is term-closed and its unary
sets are exactly \(D_x\) by (1). Apply Lemma~\ref{minimal} to obtain
\(E_x\mathrel{\lhd\!\lhd}D_x\), \(x\in W\), and a stable family at width \(k-h\)
supported there. Since each \(D_x\) on \(W\) is bad, \(|E_x|\le d-1\).

For each primitive scope \(C\) meeting \(W\), put \(I=C\cap W\) and impose
\(S(I)\cap\prod_{x\in I}E_x\) on \(I\). Impose the unary lists \(E_x\) throughout
\(W\). These relations have arity at most \(r\) and are preserved by \(w\).
The smaller family just obtained satisfies all these constraints locally. Since
\(k-h=K_{d-1}\), outer induction yields an assignment \(g\) on \(W\) inside
the \(E_x\) with \(g|_I\in S(I)\) for every such scope.

\paragraph{A map at the original width.}
Define \(f_x(a)=g_x\) if \(x\in W\) and \(a\in D_x\), and put \(f_x(a)=a\) elsewhere.
We show \(f_C(S(C))\subseteq S(C)\) for every primitive scope. If \(C\) misses
\(W\), or a section is outside the event (1) on \(C\cap W\), it is fixed.
For a scope meeting \(W\) set
\[
 R=S(C)\cap\prod_{z\in C}D_z,\qquad E_z=D_z\quad(z\in C\setminus W).
\]
Every section in the event belongs to \(R\). The relation \(R\) is a subalgebra
and projects onto each \(D_z\). Indeed each prescribed element has a surviving
pair with an allowed value at a coordinate of \(I\); extend that pair over \(C\)
and apply (1) and the formula for \(D_z\). If the prescribed element is already
at that coordinate, extend its unary section. Also \(g|_I\) extends to a tuple
of \(R\) because it belongs to \(S(I)\). Thus \(R\) meets \(\prod E_z\).

Use Barto's rectangularity theorem~\cite[Theorem III.7]{barto} for this subdirect
relation and the minimal absorbing \(E_z\mathrel{\lhd\!\lhd}D_z\). Its criterion
for a tuple in \(\prod E_z\) is membership of its restrictions in the projections
of \(R\) on each strongly connected component of the coordinate implications
\[
             i\longrightarrow j\qquad\text{if}\qquad
            (\operatorname{pr}_{ij}R)^+[E_i]\subseteq E_j.
\]
There is no arrow from \(i\in C\setminus W\) to \(j\in I\): the image of \(E_i=D_i\)
is \(D_j\) and \(E_j\) is proper. Every component lies wholly on one side.
On the inside the new tuple agrees with a lift of \(g|_I\). On the outside it
agrees with the original tuple of \(R\). The criterion puts the new tuple in \(R\).

For any surviving section on any context, each visible primitive constraint
is therefore satisfied after applying \(f\). Transport the entire stable family
by the coordinate maps. It still has width \(k\). On \(x\in W\) its values lie in
\((P_x\setminus D_x)\cup\{g_x\}\), a strict reduction since \(|D_x|\ge2\).
Conservativity preserves the restricted lists. Inner induction now gives a solution
to the restricted instance and hence to the original one. Only the smaller branch
in the outer induction paid for the \(h\) extra context variables.

\section{The terminal case and the boundary}

It remains to treat the case where no nonempty subset of any \(P_x\) is bad.
Take a cyclic term \(t\) of prime arity \(p>\max(|A|,2)\), which exists for
a finite idempotent Taylor algebra~\cite[Theorem II.2]{barto}.
For distinct \(a,b\in P_x\), the value of \(t(a,\ldots,a,b)\) belongs to
\(\{a,b\}\). If it were \(a\), cyclicity would make \(\{a\}\) absorb
\(\{a,b\}\), contrary to the terminal condition. Therefore the value is \(b\)
in every exceptional position. As in Barto's proof of Theorem IV.1, the term
\(m(x,y,z)=t(x,y,\ldots,y,z)\) is Mal'tsev on every \(P_x\).
Extend these restrictions to one conservative Mal'tsev operation \(m^*\) on \(A\):
return \(z\) when \(x=y\), return \(x\) when \(y=z\), and use \(m(x,y,z)\)
otherwise. It agrees with \(m\) on every \(P_x\). Intersect each primitive relation
with the product of its lists. The resulting relations and the unary lists are
preserved by \(m^*\).

Apply the lemma below to the finite language of \(m^*\)-invariant relations
of arity at most \(r\). Its hypothesis holds since \(K_d\ge r\). This completes
the induction for Theorem~\ref{main}.

\begin{terminallemma}
Let \(B\) be a finite template with a conservative Mal'tsev polymorphism and
maximum relation arity \(r\ge1\). A stable family at width \(r\) on a
\(B\)-instance yields a solution.
\end{terminallemma}
\begin{proof}
We use the structural theorem of Bodirsky and Moorhead: some finite sapling
\(P=P^{n,t}\) primitively positively constructs \(B\)~\cite[Theorem 87]{bm}.
We describe how to carry pins through this construction and how to choose
one leaf at each variable. The ordered choice of an odd branch follows the
sapling argument of Gkantzounis~\cite[Appendix Z]{gk}. Here the different
pins distinguish branches directly.

\emph{Passing the witnesses to the sapling.}
By the definition of the construction there are homomorphisms
\(u:B\to D\) and \(v:D\to B\), where \(D\) has domain \(P^e\) and
each relation of \(D\) is defined by existential quantifiers and a conjunction
of atomic formulas over \(P\), including equality. Replace each original
variable by \(e\) coordinates and each constraint by its defining formula,
with fresh existential variables for each occurrence. For every surviving
assignment on the original scope \(C\), fix one satisfying evaluation of
this formula with boundary values given by \(u\). Such an evaluation exists
because \(u\) preserves the relation. Repeated occurrences use the same
boundary coordinates.

Choose a compatible signed witness for each pin of the original stable family,
including the empty pin, and index these choices by \(j\), with \(j=0\) for
the empty pin. For each \(j\), push its weights on \(S(C)\) through the
fixed evaluations to every atom of the formula and reduce modulo two. This
gives tables supported on legal tuples. Their unary marginals agree: inside
one formula they come from the same evaluations, and at a shared boundary
coordinate they are the image of the same original unary marginal. This
also supplies marginals at isolated coordinates. At each new variable \(x\)
let \(D_x\) be the values occurring in those evaluations, or the images of
the original unary sections for a boundary coordinate. For each \(a\in D_x\)
some table family has unary marginal \(\delta_a\) at \(x\): pin a preimage
section on \(C\) for an existential variable or a unary preimage for a boundary
coordinate. These pins require at most \(r\) original variables.

\emph{Selecting a leaf.}
Write \(p_x(E)\) for the vector whose \(j\)-th coordinate is the mass of
\(E\subseteq P\) in the \(j\)-th unary marginal at \(x\). Order the finite
set of such vectors once for the instance. The root has mass one at index
zero. At a node of odd mass at that index, follow the child with least vector
among its odd children. There is an odd child by additivity. If two disjoint
children are odd, one contains a value \(a\in D_x\), and the witness pinned
at \(a\) gives their vectors different entries. Thus the choice is unique
and ends at a surviving leaf.

We verify the named relations of \(P^{n,t}\)~\cite[Sections 4.5--4.6]{bm}.
At each level a node has \(n-1\) outer singleton leaves and one inner
child. At height zero there is one leaf. At height one, unary relations hold
by support. For a relation whose coordinate projections are injective,
each tuple gives the same vector in all its coordinates, by the atom tables.
The same least eligible tuple is therefore chosen in every coordinate.
This covers the permutation graphs and diagonals at height one. For the
remaining Boolean relation \(a_1+a_2+a_3=1\) over \(\Fp\), each coordinate has
exactly one odd Boolean value. Its selected bit is the mass of value one.
Summing these three masses in the atom table at index zero gives one.
The full binary relation always holds.

At greater height a uniform relation consists of an inner copy of a named
relation \(R\) at the preceding height and a disjoint outer relation \(Y\)
whose coordinate projections are injective. The inner child has the same
vector in every coordinate, namely the vector of masses of all inner tuples.
Each outer tuple likewise gives a single vector shared by its coordinates.
The choices consequently select one outer tuple or all enter the inner child.
In the latter case restrict each atom table to its inner tuples. The
distinguished mass is odd, and the vectors of all descendant events agree
with their original unary vectors, since no outer tuple contributes to
them. Thus the same separation by pins and the induction on height apply.
This proves the assertion for uniform relations, also when the induction
starts with a restricted table of odd mass.

The remaining named binary relation, apart from the full relation, is the
canonical transfer. Write \(\psi_i\) for the embedding from height \(t-1\)
to height \(t\) that skips outer layer \(i\) and sends the terminal leaf to
the terminal leaf. The transfer is the graph
\(\{(\psi_0(a),\psi_{t-1}(a)):a\in P^{n,t-1}\}\). Inserting a skipped
layer with zero vectors on its outer leaves commutes with selection.
Indeed a skipped top layer forces the inner child, and for a deeper
insertion all top child vectors are unchanged, so induction applies if
the inner child is chosen. Both marginals on a transfer atom are therefore
embeddings of the same choice. Equality atoms at any height have identical
coordinate vectors at every leaf and are also respected.

The boundary tuples now solve the instance in \(D\). Applying \(v\) gives a
solution in \(B\).
\end{proof}

Gkantzounis proves a related completeness theorem for saturated affine level
two using a single model~\cite[Theorem Z.4]{gk}. The preceding proof uses
the witnesses at individual pins supplied by cohomological consistency.

\paragraph{A consequence for the general question.}
Lemma~\ref{minimal} also holds for any fixed finite idempotent Taylor algebra,
using its subalgebras throughout. Thus a negative answer to Question 13 would
give a fixed multisorted counterexample whose sorts are absorption-free
subalgebras. Indeed restrict each unsatisfiable accepted instance to the minimal
absorbing choices at a loss of \(h-1\) in width. Minimal absorbing subalgebras
are themselves absorption-free by transitivity of absorption. A witness for
transitivity is obtained by applying the inner absorption term to the row
outputs of the outer one: at most one row contains an exceptional argument.
There are only finitely many
sorts and typed restrictions of the original finite language. They can be encoded
in one template by taking their tagged disjoint union and adding unary sort
predicates. Its WNU acts within each sort as before. On mixed sorts return
the repeated value when all but one entries agree, and the first entry otherwise.
Consequently a counterexample cannot have the original WNU conservative on
every one of its absorption-free subalgebras. Theorem~\ref{main} would apply to
the disjoint union in that case.

\paragraph{A four-element obstruction to the same replacement.}
Take \(A=\Fp\times\{0,1\}\) with operation
\[
 w((x,i),(y,j),(z,k))=(x+y+z,\min(i,j,k)),
\]
and \(B=\Fp\) with ternary sum. The graph \(R\subseteq A\times B\) of the first
projection is subdirect and compatible. The block \(E=\Fp\times\{0\}\) absorbs
\(A\) under \(w\) and is minimal. On \(E\) every ternary-sum term is affine
with coefficient sum one, so no singleton absorbs \(E\). The same holds on \(B\).
For \(E_1=E,E_2=B\) there is an implication from the first coordinate to the
second and none back. Both marginals of \(R\cap(E\times B)\) are full, yet
\(((0,0),1)\) lies outside \(R\). These nonconservative coordinates defeat the
rectangular replacement used above. The relation itself is functional.

The obstruction can also occur inside an absorption-free unary domain.
Let \(C=\{0,1,2\}\) with cyclic wins \(0\succ1\succ2\succ0\). On a triple with
two distinct elements return their winner, on constant triples return their
value, and on three distinct elements return the first argument. This is a
conservative WNU. Every proper nonempty subset of \(C\) contains a value
losing to one outside it. On this pair every term is the semilattice meet of
its occurring variables, so one outside input in an occurring position
defeats absorption. Now \(A'=\Fp\times C\), with the product WNU, is
absorption-free. An absorbing subalgebra projects onto \(C\), and its nonempty
fibre at each colour absorbs the affine algebra \(\Fp\), hence is full.
Yet the four-element block \(\Fp\times\{0,1\}\) inside \(A'\) and the graph
of the first projection give exactly the failed replacement above. In this
example both original unary domains already pass the minimal-absorption step.

\section{Subdirect products of abelian and simple quotients}

The two coordinates of the six-element obstruction can be retained separately.
The following criterion extends that observation to all primitive relations of
an algebra. Here abelian has its usual universal-algebraic meaning. A finite
abelian Taylor algebra is term-equivalent to an affine module~\cite[Theorem 2.4]{minimalTaylor}.

\begin{theorem}\label{quotients}
Let \(\alg\) be a finite idempotent Taylor algebra with common absorbing
arity \(h\). Suppose each absorption-free subalgebra has its points
separated by its abelian and simple nonabelian quotients.
For \(\alg\)-invariant relations of arity at most \(r\ge1\), \(\Coh_k\)
decides satisfiability at width
\[
                  k=\max\{3,\,h-1+\max(2,r)\}.
\]
\end{theorem}

\begin{proof}
Take the greatest stable family \(S\) at width \(k\). Apply Lemma~\ref{minimal}
with \(m=\max(3,r,h-1)\) and write \(T\) for the resulting family, of width
at least \(\max(2,r)\). The restricted relations
\(R_C=S(C)\cap\prod_{x\in C}E_x\) on primitive scopes are subdirect onto
the full \(E_x\), even if \(T(\{x\})\) is smaller than \(E_x\).
Each \(E_x\) is absorption-free. Embed it into the product of its separating
quotients by the diagonal map of quotient homomorphisms. A singleton can use
one trivial quotient. Every factor is absorption-free, since the inverse
image of a proper absorbing subalgebra under a surjection would absorb
\(E_x\).

Treat the quotient coordinates at each variable as separate positions. Use
as relations the images of all \(R_C\) and the image of \(E_x\) on its own
positions. The latter requires the selected quotient values to lift at each
variable. All these relations are subdirect, and any solution to them pulls
back through the embeddings to a solution of the original instance.

Consider one such relation \(R\). Make a single factor \(P\) out of the
projection of \(R\) to all its abelian positions, omitting this factor if
there are none. This subalgebra of a product of abelian algebras is abelian
and belongs to the same idempotent Taylor variety, so it is affine and
absorption-free. For the nonabelian positions, identify positions with
equal projection kernels on \(R\). Two such positions determine each other
by an algebra isomorphism because both projections are onto. Retain one
representative per class. The remaining kernels are distinct, including
the kernel of the projection to \(P\) when present, since an abelian
algebra cannot be isomorphic to a nonabelian one. The projection after
discarding the redundant positions is injective, so its coordinate kernels
remain distinct.

The rectangularity theorem of Barto and Kozik in
Bergman and DeMeo's formulation~\cite[Theorem 5.5]{bd} now says that this
relation is the full product of its remaining factors. Indeed it is
subdirect, at most one factor is abelian, the others are simple nonabelian,
and every factor is its own minimal absorbing subalgebra. The required
intersection with their product is nonempty. The assertion is immediate
with at most one factor. Thus the original relation imposes just membership
of the abelian projection in \(P\) and the indicated isomorphism graphs.

Choose a single signed witness for the empty pin in \(T\). The finite
product of the occurring abelian algebra types is abelian and Taylor. Its
affine heap term therefore induces a common abelian heap term on all those
factors. Choose an origin on each factor. At a quotient position of \(x\)
take the group average of the pushed-forward unary weights of \(x\).
On any relation, pushing the weights on its original scope to its abelian
positions produces an integer combination of mass one supported on \(P\).
The combination belongs to \(P\), since \(P\) is closed under this heap.
Its coordinates are the chosen averages by marginal compatibility. This
also works for the image relation of a single \(E_x\).

On nonabelian positions join an edge for each graph isomorphism above,
including edges from the same original variable. In each connected component
choose a root position at \(x\) and the image there of any \(a\in T(\{x\})\).
Take a witness pinned at \(a\). On each edge the two pushed-forward marginals
are transported by its isomorphism: the weights on the original scope are
supported on that graph. This holds also on the reverse edge. The root
marginal is a point mass, so every path transports it to the marginal
at its endpoint. All paths to the same position give the same value.
Choose these values throughout the component. They satisfy every graph
edge. Together with the abelian averages they satisfy every relation,
including each variable's image relation. Only original scopes and
singleton pins were used.
\end{proof}

For the six-element example, the cyclic winner algebra \(C\) is simple.
Merging any two colours in a congruence would also merge the third, which
beats one and loses to the other. The algebra is nonabelian, since its
two-element semilattice subalgebras have no Mal'tsev term. Every
absorption-free subalgebra of \(\mathbb F_2\times C\) projects in \(C\)
to a singleton or all of \(C\), as a two-colour semilattice has a proper
absorbing subalgebra. The other projection is abelian. These projections
separate elements, so Theorem~\ref{quotients} decides the full invariant
language of this example at each fixed arity.

The quotient hypothesis already fails for the group heap on \(S_3\).
A subheap is a subgroup coset. Translate an absorbing coset to a subgroup
\(H\). For any group element \(g\), put \(g\) in argument \(i\) of its
absorbing term and the identity elsewhere. The result is \(g^{c_i}\in H\)
and the exponents sum to one, by induction on the heap term. Their
product gives \(g\in H\), hence the whole group heap is absorption-free.
Its congruences correspond to normal subgroups. On \(S_3\) the only
nontrivial proper quotient is the sign quotient, which identifies the two
three-cycles. Goel's solvable-group lifting theorem covers this example~\cite{goel}.

\begin{corollary}\label{si}
If Question 13 is false, there is a fixed multisorted counterexample with
absorption-free subdirectly irreducible coordinate algebras, allowing
singleton coordinates. Some nontrivial coordinate algebra is nonabelian
and nonsimple.
\end{corollary}
\begin{proof}
For each finite \(E_x\) use its subdirect representation by subdirectly
irreducible quotients. Explicitly, for each unequal pair take a congruence
maximal among those failing to identify it. Every larger congruence
identifies the pair, so their intersection is strictly larger, giving
a least nonzero congruence on the quotient. Their quotient maps jointly
separate points, and all quotients remain absorption-free.

Apply this construction after Lemma~\ref{minimal} to any unsatisfiable
accepted instance. Use the image relations constructed in the proof of
Theorem~\ref{quotients}. A context of \(t\) new positions has at most \(t\)
original owners. Map a surviving section on those owners to its indicated
quotient values. These maps commute with restriction and satisfy each
visible image relation, so their images transport every pin and its integral
witness at width \(t\le k-h+1\). A solution would lift to the original
instance. The available quotient sorts, the numbers of positions per
variable and the original arity have fixed bounds. Hence all resulting
relations belong to one finite typed language, which can be encoded by
the tagged union above. If every position were abelian or simple, the
subdirect relation decomposition and marginal choices in
Theorem~\ref{quotients} would solve each of these instances as soon as
their bounded primitive arities were visible. Thus some nonabelian
nonsimple sort is essential in arbitrarily high-width examples.
\end{proof}

\section{An affine extension of the three-colour tournament}

The preceding theorem can fail to separate points in the same quotient fibre.
We give a case in which its lifting obstruction is nevertheless detected
by local weights. Let \(p\) be a prime, \(V\) a finite-dimensional vector
space over \(\mathbb F_p\) and \(C\) the three colours with the cyclic wins
used above. Put \(s=p+1\). Define \(t:C^s\to C\) to return the common
entry on constants, the winner on inputs using exactly two colours, and
the first entry otherwise. Choose any \(\lambda:C^s\to V\) vanishing on
constants and invariant under moving one exceptional input among repeated
equal inputs. On \(V\times C\) put
\[
  w((u_i,c_i)_{i=1}^s)=
  \left(\sum_{i=1}^s u_i+\lambda(c_1,\ldots,c_s),\ t(c_1,\ldots,c_s)\right).
\]
This operation is idempotent and WNU.

\begin{theorem}\label{twist}
For every such \(p,V,\lambda\), width \(\max(3,h+r)\) decides all
\(w\)-invariant instances through arity \(r\ge1\). Here \(h\) is the
common absorbing arity for \((V\times C;w)\).
\end{theorem}
\begin{proof}
Apply Lemma~\ref{minimal} to the greatest accepting family with
\(m=\max(3,r,h-1)\). Retain its family \(T\) at width at least \(r+1\),
and use the relations \(R_C=S(C)\cap\prod E_x\) and the unary \(E_x\)
as above. In this proof write \(J\) for a constraint scope to distinguish it
from the colour set \(C\). The colour image of each \(E_x\) is absorption-free.
It is a singleton or all three colours, since on a pair the induced operation
is semilattice meet. The three-colour algebra is simple nonabelian for this
arity too, by the same two-colour argument above. Therefore the colour
projection \(P_J\) of each \(R_J\) is specified by constants and graphs
of isomorphisms on three-colour positions. This is the nonabelian part
of the rectangularity argument in Theorem~\ref{quotients} applied to the
subdirect colour relation.

For \(a\in P_J\), the nonempty vector fibre is an affine subspace of
\(V^J\). At a fixed colour tuple the operation is \((p+1)\)-fold sum,
which gives the affine heap by using \(p-1\) copies of its middle input.
Denote the direction space at \(a\) by \(U_a\). For \(a,b\in P_J\) put
\(e=t(a,\ldots,a,b)\) coordinatewise. Varying one chosen lift of \(a\)
or of \(b\) shows \(U_a,U_b\subseteq U_e\). Now \(P_J\) is a product of
independent three-colour positions, repeated through isomorphisms.
At one independent position, keep all others fixed and move from a colour
to a colour beating it. Then \(e=b\), because the repeated positions
respect the win relation. These moves connect the whole product in both
directions by the directed three-cycle. Consequently all \(U_a\) equal
one \(U_J\), also when the colour projection is a singleton.

For a basis of linear forms \(L\) annihilating \(U_J\), define
\(f_{J,L}(a)=L(v)\) on \(P_J\) using any vector lift \(v\).
At colours \(a\), the vector constraints are exactly
\(L(v)=f_{J,L}(a)\). Compatibility gives, for \(a^1,\ldots,a^s\in P_J\),
\[
 f_{J,L}(t(a^1,\ldots,a^s))=
 \sum_i f_{J,L}(a^i)+
 L\big((\lambda(a^1_x,\ldots,a^s_x))_{x\in J}\big).
 \tag{2}
\]

Connect the three-colour variables by the graph isomorphisms from every
scope. A witness pinned at a surviving root value transports its colour
point mass along every edge, as in Theorem~\ref{quotients}. Each cycle
permutation fixes that colour. The automorphisms of the cyclic tournament
are the three rotations, so such a cycle acts identically. Thus all
global colour assignments form a product \(C^b\), one free root colour
per component, with the singleton colours fixed. The map from roots to
all positions commutes with \(t\).

Take any linear dependence among the vector rows, extending each row by
zero off its scope. Let \(F:C^b\to\mathbb F_p\) be the same linear
combination of their right-hand sides evaluated on global colours.
In (2) all twist terms cancel because the total coefficient as a linear
form on each variable's \(V\) is zero. Hence
\(F(t(d^1,\ldots,d^s))=\sum_i F(d^i)\). The tuple
\(t(a,\ldots,a,b)\) is the coordinatewise winner and equals
\(t(b,\ldots,b,a)\). Their values under \(F\) are respectively \(F(b)\)
and \(F(a)\), since \(p=0\) in the field. Thus \(F\) is constant.

We show that this constant is zero. Fix one witness for the empty pin in
\(T\) and reduce it modulo \(p\). Its marginals on at most \(r\) root
variables define a linear functional \(M\) on functions of all the roots
with \(M(1)=1\). For precision, at each root take as a basis the constant one
and the point indicators except at one reference colour. Give each product
basis element of support at most \(r\) its marginal expectation and assign
zero to higher-support elements. Consistency makes this functional agree with
every root marginal on local functions.

For a row \((J,L)\), \(M\) on its right-hand side is also its expectation
on the actual positions in \(J\). Indeed any surviving pair in a graph
component obeys the transported colour bijection, since pinning the pair
transports one point mass to the other along the graph. Discard duplicate
components in \(J\), then exchange one retained position at a time for
its root. Each exchange takes a joint marginal on at most \(r+1\)
positions, in which the two colours are tied by their bijection. Thus the
expectations agree. On the actual scope \(f_{J,L}=L(v)\) on the support,
so summing the local expectations in the dependence gives zero by unary
compatibility and cancellation of the vector rows. Therefore \(M(F)=0\),
and \(F=0\) as it is constant and \(M(1)=1\). For any global colours every
row dependence now vanishes on the right-hand side. Linear algebra gives
a vector solution at those colours, satisfying all primitive and unary
constraints.
\end{proof}

This includes a six-element absorption-free, nonabelian, nonsimple
subdirectly irreducible algebra. Take \(p=2\), \(V=\mathbb F_2\) and
let \(\lambda\) be one at the single ordered triple \((0,1,2)\) and zero
elsewhere. Absorption-freeness follows by projection to the tournament
and then by absorption-freeness of each vector fibre. Every nontrivial
congruence contains the kernel of the colour projection. Indeed, an
identified pair differing in vector bit can be sent to one colour with
its bits still different by using two equal parameters of the winning
colour. The same operation then propagates an identified bit pair to
every colour. For two distinct colours with equal bits, use the variable
in the position of its first colour in \((0,1,2)\), fixing the other
positions to the two indicated colours and zero bits. Exactly one input
incurs the twist, reducing to unequal bits. The quotient tournament is
simple nonabelian, so its kernel is the unique proper nonzero congruence.

There is also an explicit four-ary invariant language here with no
conservative WNU and no Mal'tsev polymorphism. Include equality of colours,
the pullback of the graph of meet on two colours, and the four-ary
relation on pairs of same-colour elements whose bit differences agree.
The twists cancel in the latter relation. Its preservation forces the
bit of any polymorphism, for fixed input colours, to be a linear form
of the input bits plus a colour-dependent constant. Indeed differences
for a shift of the input bits are independent of both base bits and
colours, and successive shifts add. An idempotent induced operation on
the two colours preserves meet, so it is the meet of a nonempty subset
of its inputs. A WNU must use every input of that meet. If it were
conservative, placing the only winning colour at position \(i\) would
force its bit form to be projection \(i\) for every \(i\), which is
impossible. A meet of projections cannot satisfy the two Mal'tsev
identities either.

\paragraph{Where the lifting proof stops.}
For an affine quotient, a dependence can impose a nonconstant condition
on global quotient solutions. For example use three variables
\((v_i,c_i)\in\mathbb F_p^2\). On the three edges of a triangle require
equal colours. Require respectively \(v_2-v_1=0\), \(v_3-v_2=0\),
and \(v_1-v_3=c_1\). Each edge projects onto every common colour.
The sum of the rows forces \(c_1=0\), so only one global colour choice
lifts. All these constraints are affine and are decided by integer
consistency. The example isolates the failure of the constancy inference
when the quotient operation is itself affine. A general extension can
require choosing quotient solutions subject to further obstructions.

\paragraph{Verification.}
The accompanying Lean file \texttt{ConservativeReplacement.lean} proves
transport of every pinned integral witness,
the component pasting step given rectangularity, and the cancellation-to-constancy
step in characteristic two. A separate enumeration checks all 203 partitions
of the twisted six-element algebra. Direct vector search verifies 480 triangle
lifts in characteristics two, three and five. The terminal lemma and the
three main theorems have mathematical proofs in this paper.

\paragraph{Author contributions and use of AI.}
Peiwei Wu and Qian Peng posed the follow-up problem of extending the group-coset result
to Ó Conghaile's fixed-template question and requested a direct justification of
the conservative Mal'tsev terminal step. Codex developed the argument for
conservative polymorphisms, quotient coordinates and affine extensions,
checked the stated literature inputs, developed the Lean and finite checks,
and drafted this note.

\end{document}